\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Six unknowns over all quadratic orders},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Six unknowns over all quadratic orders}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Given a computably enumerable subset of the natural numbers
we construct one integer polynomial representing it in six
unrestricted variables over every order of every quadratic
number field. We use the integer construction of Sun and
Xie. At the expanding real place we reduce a Pell point by
a power of its base. At the other real place the equation
bounds the remaining coefficient. Its norm forces that
coefficient to vanish. An index congruence now recovers
four ordinary integer digits. A uniform bound for the sign
multiplier allows us to lift the witnesses through any
conductor. In imaginary quadratic fields a trace estimate
and complex reduction give the corresponding descent.
The two constructions exclude one another over fields of
opposite signature, so their product works for both.
There are no solutions with all six coordinates in the
ordinary integers. Over real quadratic orders five variables
suffice if the last is nonnegative at one real place.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.

\section{Introduction}
Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} proved that every computably
enumerable set of natural numbers admits a polynomial
representation over the integers. Passing to an order
\(R\) in a quadratic field retains the old solutions and
may introduce new ones. The problem is to control those
extra solutions with few additional unknowns.

Sun~\cite[Theorems~1.1 and 1.2]{SunQuad} gives bounds of
sixteen unknowns over imaginary quadratic integer rings
and fifteen over real quadratic integer rings.
Zhang~\cite[Theorem~1.3]{ZhangQuad} transfers an arbitrary
finite system over \(\Z\) to the maximal order of a fixed
quadratic field with three additional unknowns.
Sun and Xie~\cite[Theorem~1.1]{SX} give five unrestricted
integer unknowns and a four-variable version with one
nonnegative coordinate. Applying the transfer to their
five-variable representation gives an eight-variable
bound for each maximal order. This last comparison
combines the two preprints.

We use the internal congruences of the Sun--Xie construction.
The extra index used to certify the slow data is already
present in its second Pell equation. To make this index
work over every real quadratic order, we change the base
of that equation without changing its residues at the old
moduli. In the imaginary case the two auxiliary square
roots have a different relation. In both cases the
conductor enters only in the choice of witnesses.

\begin{theorem}\label{th:opening102}
Given the integer construction of~\cite[Proposition~9.3]{SX}
for a computably enumerable set \(\mathcal A\subseteq\mathbb N\),
there is a polynomial \(G\) with ordinary integer coefficients
such that for every \(e\in\mathbb N\) and every quadratic
order \(R\),
\[
     e\in\mathcal A\quad\Longleftrightarrow\quad
     \exists\,\mathbf u\in R^6\quad G(e,\mathbf u)=0 .
\]
The same \(G\) works if the first four coordinates are
restricted to \(\Z\). It has no zeros in \(\Z^6\) at
these inputs.
\end{theorem}

Here an order is a subring containing one and having
finite index in the full ring of integers. The inputs
are ordinary nonnegative integers. The theorem follows
from Corollary~\ref{cor:quadratic102}. Choosing a
nonrecursive set proves undecidability for each such
order. The construction does not define a six-variable
test on arbitrary algebraic inputs.
Theorem~\ref{th:five102} records the separate result
with a sign restriction, which avoids the counting
argument in the appendix. We use the stated preprint
construction as a mathematical input throughout.

\section[Six variables in real quadratic orders]{Six unrestricted variables in real quadratic orders}
\label{sec:real102}

The slow and fast Pell equations play different roles after
extending the ring. A rational fast base can admit extra units
in a real quadratic extension. We change the base so that at
one real place the powers grow and at the other they stay on
the unit circle. A single index then determines the fast point.
A congruence on its ordinate recovers the rationality of the slow
parameter, the residual and the sign multiplier at once.

\begin{theorem}\label{th:real102}
Using the construction of Sun and Xie~\cite[Proposition~9.3]{SX},
every computably enumerable set \(\mathcal A\subseteq\mathbb N\)
has a representation by one polynomial
\[
                 G(e,h,E,v,y,x,t)\in\Z[e,h,E,v,y,x,t]
\]
such that for every real quadratic field \(K\), every
order \(R\) of \(K\) and every \(e\in\mathbb N\),
\[
          e\in\mathcal A\quad\Longleftrightarrow\quad
          \exists(h,E,v,y,x,t)\in R^6\quad G(e,h,E,v,y,x,t)=0.
\]
One may replace \(R^6\) by \(\Z^4\times R^2\) in the indicated
order. No integral solution has all six coordinates rational.
\end{theorem}

Neither the field nor the conductor enters the coefficients.
Write \(K=\Q(\sqrt d)\) with \(d>1\) squarefree. In particular, the construction
gives undecidability in six variables over each such order.
Theorem~\ref{th:five102} below gives five variables with
one sign condition. We also consider imaginary quadratic
fields to obtain a single polynomial for both signatures.
The real construction uses both embeddings and gives no
corresponding reduction to ordinary integers.

\subsection{A Pell equation with two different real behaviours}

For any \(T\) write \(T_n(T),D_n(T)\) for the integer
polynomials given by
\[
        (T+w)^n=T_n(T)+w D_n(T),\qquad w^2=T^2-1 ,
\]
using \(T-w\) as the inverse for negative powers.
In particular \(D_n(T)\equiv n\bmod (T-1)\).

\begin{lemma}\label{lem:mixed102}
Let \(T\in\mathcal O_K\) have real images \(T_1,T_2\) with
\[
  |T_1|\ge5,\qquad 0<T_2<1,\qquad
                     |T_1|(1-T_2)>16.
\]
Then every integral solution of \(J^2-(T^2-1)X^2=1\)
is \(\pm(T_n(T),D_n(T))\) for some \(n\in\Z\).
\end{lemma}
\begin{proof}
At the first embedding choose the square root so that
\(r=|T_1+w_1|=|T_1|+\sqrt{T_1^2-1}\).
Multiplication by a suitable power of \(T-w\) gives an
integral pair \((J',X')\) with
\(r^{-1/2}\le |J'_1+w_1 X'_1|\le r^{1/2}\).
Subtract the inverse to get
\[
       |X'_1|\le\frac{\sqrt r+1/\sqrt r}{r-1/r}
                =\frac{1}{\sqrt r-1/\sqrt r}
                \le\frac{2}{\sqrt{|T_1|}} .
\]
At the other embedding the equation gives
\(|X'_2|\le(1-T_2^2)^{-1/2}\). Thus the absolute norm of
\(X'\) is less than one. This forces \(X'=0,\ J'=\pm1\).
Undo the multiplication.
\end{proof}

\subsection{What is needed from the integer construction}

We recall the data from~\cite[Sections~4, 8 and 9]{SX} to
specify exactly when we apply the integer result.
Use the ordinary integer construction before elimination,
with a finite list of charts if necessary. Its slow coordinate
and first root satisfy
\[
 \begin{gathered}
  A=A(e)\ge3\ \text{odd},\quad \Delta=A^2-1,\quad
  Y^2=1+\Delta V(e)^2 h^2,\\
  R_0+\omega H=(A+\omega)(Y+\omega V(e)h)^C ,
                       \quad \omega^2=\Delta .
 \end{gathered}
\]
Here \(C\) is even and \(V\) includes the locks in
\cite[Lemmas~9.4 and 9.5]{SX}. Use a free residual \(E\)
in place of \(\ell\), writing \(B\) for the product of the
main half-traces and \(Z_0\) for the sum of their complementary
products with the interpolation weights. With the raw supports
\(M_\nu\), put
\[
 \begin{aligned}
 U&=24Q_0 B\prod_\nu M_\nu,\qquad q=2v+1,\\
 \alpha&=(H-H_\star(e))B^2-16 E^2 H^{2(\kappa-J_0)},\\
 C_*&=4(4\alpha+2)U^2,\qquad N=1+C_* q^2 .
 \end{aligned}
\]
We use \(J_0\) for the weight index of the construction to
reserve \(J\) for the fast half-trace. Write \(T_0=T_0(E)\)
for its programmed half-trace. We refer to the following
divisibilities as the old tests. They are the congruences
at \(Q_0,3\), the nonmixed tests on raw supports, the mixed
tests on stripped supports, and \(B\mid XZ_0-E\), the last
one recovering \(\ell\). They are imposed on the fast pair
\((J,X)\) with \(X=2x+1\).

On integral slow data \(h,Y,E,v\in\Z\) the old tests depend
only on \((J,X)\) modulo \(U\). Their numerators use integral
polynomials in this pair after fixing the slow data, including
the ordinates of the fixed powers in the binding tests. Each
modulus divides \(U\), and distinct moduli have common prime
factors only in a fixed finite set. To see the last assertion
with the additional main test, the main half-traces have
dyadic depths distinct from the shallow half-traces, and are
coprime to the odd-index ordinates. They are odd and prime
to three. Stripping a support only removes factors. This is
the separation of supports in~\cite[Lemmas~9.3--9.5]{SX}.
The original fast base is \(1+N(T_0-1)\), which reduces to
\(T_0\) modulo \(U\) and to one modulo \(N\).
We will use two consequences.
\begin{enumerate}
\item For each affirmative input there are integral slow data
and \(E\) with \(\alpha\ge0\) and a progression
\(n\equiv n_0\bmod P_0\) of odd indices giving all old tests
for the pair at \(T_0\). One may include the period modulo
\(U\) and \(2U\) as factors of \(P_0\). Indeed the mixed
forward construction gives one such index, and the recurrence
matrix is invertible modulo \(U\). These choices precede \(q\).
\item If the data are ordinary integers and an integral pair
on the original fast conic satisfies all old tests and
\(N\mid X^2+1\), then the input is affirmative. This is
the reverse direction of~\cite[Proposition~9.3]{SX}, with
\(\ell=(XZ_0-E)/B\). In particular the sign test applies
over the ordinary integers.
\end{enumerate}

Two facts hold even before descent to rational integers.
First, for \(h\) an algebraic integer every raw support
is nonzero on both slow branches. Indeed in the formal quadratic
algebra modulo two, \(\omega^2=0\) and
\((Y+\omega Vh)^2=1\). Each parent unit
\((A+\omega)(Y+\omega Vh)^{C2^i}\) reduces to \(1+\omega\).
Its ordinate and every required half-trace are units modulo
two. The stripped supports are nonzero as quotients by
nonzero constants. Second, \(T_0\) is integral when \(h,Y,E\)
are algebraic integers. In the quadratic coefficient algebra
the same even power is one modulo \(V\). Thus
\((R_0,H)\equiv(A,1)\bmod V\). For any mixed support \(K_0\)
with seed \(\rho\) and clearing \(\delta\), the lock
\(\rho^2\delta\mid V\) gives
\[
       K_0\equiv\rho\bmod \rho^2\delta,\qquad
       K_0/\rho,\ (1-K_0/\rho)/\delta
                  \quad\text{integral}.
\]
In~\cite[(4.10), (4.11) and Lemma~9.5]{SX} these are the
divisions in the programmed trace. All assertions here use
congruences, without a Pell classification over \(K\).

\subsection{Choosing the unit and the new base}

Take an integer polynomial \(D=D(e,h,E)>0\) of the form
\[
       B_1(u)=1+(3u+1)^2,\qquad
       D=\big(10(1+e^2)B_1(h)B_1(E)\big)^a .
\]
For real \(u\), \(B_1(u)\ge\max(1,u^2)\). For an imaginary
quadratic integer the same inequality holds in modulus since
a nonzero \(u\) has \(|u|\ge1\), and
\((3|u|-1)^2-1\ge |u|^2\). We will use this choice also
when excluding the real construction in imaginary fields.
At integral data over \(K\), put \(D_* = |N_{K/\Q}D|\).
For sufficiently large fixed \(a\), at both embeddings
\[
  100,\ |h|,\ |Y|,\ |E|,\ |U|,\ |1/U|,\ |C_*|,\ |1/C_*|,\ |T_0|
                          \ \le\ D_* .
\]
Indeed \(Y\) has the displayed monic equation and all side
expressions are polynomials up to fixed input denominators
which are nonzero rational integers. Reciprocals of the nonzero
integers \(U,C_*\) are bounded by their absolute values at the
other embedding. Nonvanishing of \(C_*\) follows since
\(\alpha\) is integral. Let \(F=F(e)>0\) be an integer
polynomial divisible by the input denominators in the old
tests and in \(T_0\), including any constant clearing factors.

With \(y\) the additional free parameter choose one of four
constants \(i=1,2,3,4\), and set \(k=100000001\) and
\begin{equation}\label{eq:unit102}
 \begin{aligned}
 M&=100 F^2 D^{24} U^2 q^k N^2,\qquad Z=M(i+5y),\\
 S^2&=1+Z,\qquad r^2=Z,\qquad \epsilon=S+r .
 \end{aligned}
\end{equation}
The exponent is chosen only for the lifting argument.
None of \(q,N,Z\) can vanish at integral parameters, since
\(q,N\) are one modulo two and \(i+5y\ne0\).
Here the parameters lie in a real quadratic field, so \(D\)
cannot vanish. The roots need not yet belong to that field.

Assume now that the parameters and all displayed roots lie
in \(\mathcal O_K\). The element \(\epsilon\) is a unit with
inverse \(S-r\). Its conjugate equals \(\pm\epsilon^{-1}\),
so \(4Z=(\epsilon-\epsilon^{-1})^2\) is rational even for
a unit of norm minus one. Consequently \(Z\in\Z_{>0}\).
Write \(z=\sqrt Z\), the common absolute value of \(r\)
at both embeddings. We claim that
\[
                    z^2\ge D_*^{12},\qquad
           \max_\iota|\iota(q)|\le 4 z^2 .
\]
Indeed \(z^4=|N_{K/\Q}Z|\ge D_*^{24}|N_{K/\Q}(qN)|^2\).
For the second write \(Q=\max|\iota(q)|\), attained at
embedding one. If \(Q>4D_*\), then
\(|N_1|\ge Q^2/(2D_*)\). Either \(|q_2|\ge1/(2D_*)\),
giving \(|N_{K/\Q}q|\ge Q/(2D_*)\), or
\(|N_2|\ge1/2\), giving \(|N_{K/\Q}N|\ge Q^2/(4D_*)\).
Since \(z^2\ge D_*^{12}|N_{K/\Q}(qN)|\), both alternatives
suffice. This also explains why a large unit in \(q\) cannot
escape the bound.

Set
\begin{equation}\label{eq:salem102}
 L=1+Z^3,\qquad
 P=L^4 N^2(1-T_0+U^2 Z^2),\qquad
 T=1-\epsilon^{60}P .
\end{equation}
At either real embedding \(1-T_0+U^2 Z^2\) lies between
\(z^3\) and \(z^5\), since \(D_*\le z^{1/6}\) and
\(z\ge100^6\). Also \(|N|\le z^5\) by the bound on
\(q\), so \(|N|\ge z^{-5}\) by integrality at the other
embedding. In particular \(z^{17}\le P\le z^{40}\)
at each embedding. Order the embeddings so
\(s=|\epsilon_1|\ge1\). The identity
\(2r=\epsilon-\epsilon^{-1}\) gives \(s\ge z\).
Then \(1-T_2=s^{-60}P_2<1/2\) and
\[
             |T_1|(1-T_2)\ge P_1 P_2/2>16 .
\]
Thus the new base meets Lemma~\ref{lem:mixed102}.
We have chosen a negative value at the expanding place
so that the value at the second place lies below one.

\subsection{Recovery from a fast point}

Take the fast equation and two further divisibilities
\begin{equation}\label{eq:extra102}
 \begin{aligned}
 J^2&=1+(T^2-1)X^2,\qquad N\mid X^2+1,\\
 L^4&\mid X-h-LE-L^2v-L^3Y .
 \end{aligned}
\end{equation}
The new digit condition alone will be required before
returning to the ordinary integers. By the lemma the pair
is \(\eta(T_n(T),D_n(T))\), with \(\eta=\pm1\).
Since \(T\equiv1\bmod L^4\),
\[
                  h+LE+L^2v+L^3Y\equiv\eta n\bmod L^4 .
\]
Here \(L\) is a rational integer, and \(h,E,v,Y\) have
absolute value less than \(L/4\) at both embeddings.
Subtract the conjugate. First \(L\) divides the difference
of the two values of \(h\), so this difference is zero by
its norm. Divide by \(L\) and repeat for \(E,v,Y\).
All four are ordinary integers. Keeping the digit \(Y\)
avoids any inference about the rationality of a square
root merely from that of its square.

Now \(r/(UN)\) is integral since its square is integral, so
\(\epsilon^2=1+2r\epsilon\equiv1\bmod U\). Hence
\[
                   T\equiv T_0\bmod U,\qquad
                   T\equiv1\bmod N .
\]
Replace the pair by \(\eta(T_n(T'),D_n(T'))\) at
\(T'=1+N(T_0-1)\). The two pairs agree modulo \(U\)
and modulo \(N\) by polynomial evaluation. In particular
the new ordinate is odd. The old tests and the sign test
pass over \(\Z\) whenever they passed over \(\mathcal O_K\),
since \(a\mathcal O_K\cap\Z=a\Z\) for integers \(a\).
The second implication of the chart construction applies.

\subsection{Lifting and the conductor}

Conversely take the affirmative integer data and \(P_0\)
above. Fix \(f>0\) with \(\Z+f\mathcal O_K\subseteq R\).
Here \(C_*=4(4\alpha+2)U^2>0\) is divisible by \(192\).
Choose any positive integer Pell unit \(A_1+b\sqrt d>1\)
of norm one with \(5\mid b\) by taking a power modulo five.
Put \(d_1=db^2\). This choice affects only the witnesses.

Take an arbitrarily large \(a_5\) with
\(a_5\equiv \nu_5(d)\bmod 2\). Apply
Theorem~\ref{th:roughspin} to the coefficient
\(C_*5^{2a_5}\), the period \(P_0\) and modulus one,
at height \(5^{5000000a_5}\). Indeed \(5000000>2A_0\)
with \(A_0=2000000\) in that theorem. We obtain a positive
odd \(q_0\) prime to five such that for \(q=5^{a_5}q_0\)
every prime of \(N\) equals one modulo four and
\((N,P_0)=1\). The size estimate implies
\[
                  qN\le 5^{16000000a_5}
\]
for all sufficiently large \(a_5\). Put \(v=(q-1)/2\).
Since \(N\equiv1\bmod5\), the integer
\[
      c=\nu_5(M)=\nu_5(100 F^2D^{24}U^2)+k a_5
\]
has the parity of \(\nu_5(d_1)\), and
\(s=(c-\nu_5(d_1))/2>20000000a_5\) for large \(a_5\).
We will arrange that \(Z/M\) is an integer prime to five.

Write
\[
      S_j+\sqrt{d_1}Z_j=(A_1+\sqrt{d_1})^j,\qquad
      B_0=\operatorname{lcm}(|M|,P_0,2f|U|N).
\]
For each exact prime power \(p^l\Vert B_0\) with \(p\ne5\)
use the order of
\(\left(\begin{smallmatrix}A_1&d_1\\1&A_1\end{smallmatrix}\right)\)
modulo \(p^l\). The five-part of this order divides that of
\(p(p^2-1)\), by reduction to \(\mathrm{SL}_2(\mathbb F_p)\)
with a \(p\)-group kernel. At primes of \(qN\) the valuation
is less than \(s\), since at most one of \(p-1,p+1\) is
divisible by five and \(p+1\le 1+5^{16000000a_5}\).
All other primes belong to a fixed finite list independent
of \(a_5\), even when the conductor is divisible by five.
Thus we can choose a positive even \(j\) divisible by all
these orders with \(\nu_5(j)=s\).

The binomial expansion gives
\(Z_j/j\equiv A_1^{j-1}\bmod5\) in \(\Z_5\).
Indeed the terms of index \(2l+1\), \(l>0\), after division
by \(j\) contain \(d_1^l/(2l+1)\) times a five-adic integer.
Thus \(\nu_5(Z_j)=s\), while away from five \(B_0\) divides
\(Z_j\) locally by the orders. In particular \(2f|U|N\)
and \(P_0\) divide \(Z_j\), since their five-parts are fixed.
Take
\[
              S=S_j,\quad r=b\sqrt d\,Z_j,\quad Z=d_1 Z_j^2 .
\]
Now \(Z/M\in\Z\) and \(\nu_5(Z)=c\). Choose \(i\) to
represent \(Z/M\) modulo five and \(y=(Z/M-i)/5\in\Z\).
We have \(r\in 2UN R\) by the conductor condition.

The integer \(L\) is coprime to \(P_0N\). Choose \(n>0\)
in the class \(n_0\bmod P_0\), congruent to a square
root of \(-1\) modulo \(N\) and to \(h+LE+L^2v+L^3Y\)
modulo \(L^4\). The first root exists by simple lifting
and the prime condition. Evaluate \(J=T_n(T), X=D_n(T)\).
The new divisibilities hold in \(R\) since \(T-1\)
is a multiple of \(NL^4\) there. Also \(T-T_0\) is a
multiple of \(U\) in \(R\), using \(r\in U R\),
\(N\equiv1\bmod U\) and \(U\mid Z\).
The old divisibilities therefore hold in \(R\), by comparing
with the pair at \(T_0\). Since \(2\mid U\), we have
\(x=(X-1)/2\in R\). The four parameters \(h,E,v,y\) are
ordinary integers as asserted.

\subsection{A polynomial in six variables}
\begin{proof}[Completion of the proof of Theorem~\ref{th:real102}]
Work over the parameter ring \(\Z[e,h,E,v,y,x]\).
Use the four successive monic quadratic equations for
\(w=(Y,S,r,FJ)\) above, taking \(F\) large enough to
clear \(T\). In the last equation the right hand side is
\(F^2+((FT)^2-F^2)X^2\). All divisions in the side
expressions have known input denominators or are explicit
divisibility tests.

For the old tests and \(N\mid X^2+1\) write the fractions
as \(a_i/b_i\), \(1\le i\le s_0\), keeping the original
moduli in the denominators. Let \(b_0\) be the product of
the fixed exceptional primes for common factors, or one
if the list is empty. Form
\[
 \Psi=
 \frac{X-h-LE-L^2v-L^3Y}{L^4}
       +\sum_{i=1}^{s_0} b_0^{i-1}
                    (a_i/b_i)^{2s_0+1}
        =\Omega/\Pi .
\]
Clear all denominators, including any powers of \(F\),
without cancellation. Thus \(\Omega,\Pi\) are integral
polynomials in the parameters and roots. The denominator
does not vanish at integral parameters over \(K\)
on any complex branch. For the old moduli this follows
from the formal reduction modulo two and nonzero input
clearings, for \(N,L\) from their residues one modulo two.

Suppose the roots lie in \(K\) and \(\Psi\) is integral.
At every prime ideal dividing \(L\), all summands except the
first are integral. Indeed \(L=1+Z^3\) is coprime to
\(F U N\), and the stripped supports divide raw supports
where \(F\) is a unit. Thus the digit test holds before
knowing rationality. The fast root \(J\) is integral by
its square since \(T_0\) is integral. Apply the recovery
above to get integral rational slow data, \(E,v\) and \(Y\).
Subtract the first term. Now all side numerators are
integral and the old denominators have the stated
common-prime property, while \(N\equiv1\bmod U\).
Away from the exceptional primes at most one term can
have negative valuation. At a prime ideal above \(b_0\)
the valuation of \(b_0\) is one or two. The nonzero
summands in the sum therefore have distinct valuations
modulo \(2s_0+1\). A failed test would give a unique
negative minimum. This proves all divisibilities in
\(\mathcal O_K\), as required. In the forward direction
each fraction belongs to \(R\) by the conductor argument.

To force the roots to lie in the field, let \(u=(h,E,v,y,x)\)
and \(\mathcal B=(2(1+e^2)\prod_i B_1(u_i))^l\). Use the determinant
of multiplication by
\[
                  \Pi\Big(t-\sum_{i=1}^4\mathcal B^i w_i\Big)
                                -\Omega
\]
in the free algebra defined by the monic equations.
After specialisation this determinant is the product over
all branches with multiplicity. We check the separating
exponent \(l\) uniformly. With \(h_0\) the absolute logarithmic
height and \(H_0=1+h_0(e)+\sum_i h_0(u_i)\), all the
\(w_i,\Omega,\Pi,\Psi\) have heights \(O(H_0)\) by the
polynomial height inequalities and monic root bounds.
The constants are effective and independent of \(l\).
For different root tuples the two terminal expressions
\(\Psi+\sum_i B^i w_i\) differ as polynomials in \(B\).
Any root of their difference also has height \(O(H_0)\).
At each embedding the modulus of the base inside \(\mathcal B\)
is at least two and at least the squared modulus of every individual
entry. Averaging the logarithms gives
\(h_0(\mathcal B)\ge l(\log 2)H_0/7\).
For sufficiently large fixed \(l\), different tuples
therefore give different terminal elements.

An integral zero selects a tuple fixed by every automorphism
over \(K\), so all roots are in \(K\) and \(\Psi\in\mathcal O_K\).
The preceding argument recovers the original integer solution.
Conversely the displayed choice of \(t\) lies in \(R\) at
a lifted solution. Taking the product over the finite chart
list and the four choices of \(i\) completes the representation.
If all six coordinates were rational, the same separation
over \(\Q\) would give \(S,r\in\Z\). But \(S^2-r^2=1\)
would force \(r=0\), a contradiction.
\end{proof}
\subsection{Five variables with a sign condition at one real place}
\label{subsec:mixed102}
\begin{theorem}\label{th:five102}
Using only the mixed part of~\cite[Proposition~9.3]{SX},
every computably enumerable set has one integer polynomial
representation in five variables \(h,E,y,x,t\) simultaneously
over the orders of all real quadratic fields with the single
restriction that \(t\) be nonnegative at one chosen real
embedding. Every such solution has \(t\) strictly positive
at both embeddings. The first three witnesses can be taken
in \(\Z\). The representation does not require
Theorem~\ref{th:roughspin}.
\end{theorem}
\begin{proof}
Omit \(v,q\), put \(N=1\), and use the old tests of the
mixed chart together with the condition \(\alpha\ge0\).
The original comparison base is now \(T_0\) itself.
In~\eqref{eq:unit102} use
\[
          M=100 F^2 D^{24}U^2,\qquad Z=My .
\]
Keep \(S^2=1+Z,\ r^2=Z,\ \epsilon=S+r\) and
\eqref{eq:salem102}. The digit condition becomes
\[
                 L^4\mid X-h-LE-L^3Y .
\]
Use the same four monic roots \(w_i\) and fraction
\(\Psi=\Omega/\Pi\), omitting the sign modulus test
and replacing the digit fraction accordingly. The denominators
remain nonzero even for \(Z=0\), since then \(L=1\).
Take \(\mathcal B\) as before with \(v\) omitted. Use
the terminal element
\[
      t=\big((2\alpha+1)Z-1\big)\mathcal B^5+
                 \sum_{i=1}^4\mathcal B^i w_i-\Psi^2 .
\]
Clear the denominator \(\Pi^2\) and use the same determinant.
The coefficient of the fifth power may depend on the
branch, but the difference between two terminal polynomials
in a formal base is still nonzero for distinct tuples,
by the coefficients of powers one to four. The height
proof gives \(w_i\in\mathcal O_K\) and \(\Psi^2\) integral,
hence \(\Psi\) integral. The digit divisibility follows
by the same coprimality argument.

Increase the fixed exponent \(l\) so at each embedding
\(\left|\sum_{i=1}^4\mathcal B^i w_i\right|<
\mathcal B^5/4\). This is a pointwise bound. Indeed at
that embedding each monic root is bounded by a fixed
power of \(2+e^2+h^2+E^2+y^2+x^2\) by successive monic
root bounds. If \(Z=0\), the leading coefficient is
\(-1\) and the last term is nonpositive, so both images
of \(t\) are negative. This excludes the degenerate case
before using the Pell argument.

We have \(Z\in\Z_{>0}\), \(z=\sqrt Z\ge D_*^6\).
The bounds for the two images of \(T\) are unchanged
with \(N=1\). The fast equation and the digit condition
therefore give \(h,E,Y\in\Z\), and the old tests transfer
to the integer pair at \(T_0\). In particular \(\alpha\)
is an ordinary integer. If it is negative, both images
of \(t\) are negative. Thus either nonnegativity condition
implies the mixed chart succeeds. Moreover after digit
recovery all denominators of \(\Psi\) are nonzero ordinary
integers. Its numerator has the same type of pointwise
bound as the roots. We can choose \(l\) to ensure also
\(\Psi^2<\mathcal B^5/4\) at both places on these branches.
For \(\alpha\ge0\) the leading coefficient is at least
\(Z-1\ge1\), proving positivity at both places.

For the converse take the integer data, progression and
conductor as before. Use a positive norm-one Pell unit
\(A_1+b\sqrt d>1\) and take a positive index \(j\) with
\(Z_j\) divisible by \(2f|U|MP_0\). Such indices exist
by the order of the determinant-one Pell matrix modulo
that integer. Set \(Z=db^2 Z_j^2,\ y=Z/M,\ S=S_j\)
and \(r=b\sqrt d Z_j\). Take \(n\equiv n_0\bmod P_0\)
and \(n\equiv h+LE+L^3Y\bmod L^4\). The preceding
conductor argument supplies \(x,t\in R\), and the sign
calculation gives the required two positive images.
\end{proof}
\section[One equation for all quadratic orders]{One equation for every quadratic order}
\label{sec:imaginary102}

A polynomial with ordinary integer witnesses has the same
witnesses in every real quadratic order. To combine separate
constructions for real and imaginary fields we need an imaginary
case that has no real quadratic points. We obtain it by changing
the two auxiliary square roots. The new equations also force the
large modulus in the digit test to be rational.

\begin{theorem}\label{th:imaginary102}
Under the same integer representation input as in
Theorem~\ref{th:real102}, every computably enumerable set
\(\mathcal A\subseteq\mathbb N\) admits a polynomial
\[
              G_-(e,h,E,v,y,x,t)\in\Z[e,h,E,v,y,x,t]
\]
such that for each imaginary quadratic order \(R\) and
\(e\in\mathbb N\),
\[
   e\in\mathcal A\quad\Longleftrightarrow\quad
   \exists(h,E,v,y,x,t)\in R^6\quad G_-(e,h,E,v,y,x,t)=0.
\]
At every such zero the first five unknowns are ordinary integers
and \(t\) is nonreal. For these inputs there are no zeros in any
real quadratic order, even at affirmative inputs.
\end{theorem}

\begin{proof}
We use the integer data, old tests and determinant of
Section~\ref{sec:real102}. The product choices of \(D\) and
\(\mathcal B\) in that section matter here. For
\(B_1(u)=1+(3u+1)^2\) one has
\[
                |B_1(u)|\ \ge\ \max(1,|u|^2)
\]
both for real \(u\) and for imaginary quadratic integers.
Indeed in the latter case either \(u=0\), or \(|u|\ge1\)
and \(|B_1(u)|\ge4|u|^2-1\). This bound keeps
\(D=(10(1+e^2)B_1(h)B_1(E))^a\) nonzero and gives the same
growth estimates with \(D_* = |N_{K/\Q}D|\). In particular
\(|T_0|\le D_*\) when the slow root lies in the field.
For \(u=(h,E,v,y,x)\) it gives
\[
  h_0(\mathcal B)\ge l(\log 2)H_0,\qquad
  \mathcal B=\left(2(1+e^2)\prod_i B_1(u_i)\right)^l
\]
by adding the logarithms at the archimedean embeddings and
using integrality. A sum of squares in place of this product
would not give the same argument in the imaginary case.

\paragraph{The two auxiliary roots.}
Keep \(M,Z\) of \eqref{eq:unit102}, including the four choices
of \(i\), and use two choices of \(\lambda\), namely \(9,18\).
In place of the previous equations for \(S,r\) and the fast
base take
\begin{equation}\label{eq:imaginary102}
 \begin{aligned}
      S^2&=1+\lambda Z,\qquad r^2=-Z,\\
      L&=1+Z^3,\qquad
      T=1-L^4N^2(1-T_0+U^2 Z^2).
 \end{aligned}
\end{equation}
Use \eqref{eq:extra102} and the same old tests, with this \(T\).
Form the same determinant over the four monic equations for
\(Y,S,r,FJ\). Take the product over charts, \(i\) and \(\lambda\).

Here and for the real polynomial we may apply separation even
over a field of the opposite signature. Indeed \(i+5y\ne0\)
at every integral \(y\), and \(U\) is nonzero by the formal
calculation modulo two on every branch. The quantities \(q,N,L\)
are one modulo two, so \(Z\ne0\) and the denominator \(\Pi\)
never vanishes. All root and fraction heights have the same
type of upper bound \(O(H_0)\), independent of the quadratic
field. Thus at any zero the separating determinant gives roots
in that field and \(\Psi\) in its ring of integers. The roots
themselves are integral by the monic equations, and \(J\) is
integral since \(T_0\) is integral there. The identity
\(S^2+\lambda r^2=1\) would give \(|r|\le1/3\) at both real
embeddings. This is impossible for a nonzero algebraic integer
in a real quadratic field.

Now take \(K\) imaginary quadratic, with conjugation denoted by
a bar. Of the two factors \(S\pm\sqrt{-\lambda}\,r\) with
product one, the larger in modulus has modulus at least
\(\sqrt\lambda\,|r|\), by subtraction. Multiply the other
factor by \(\bar r\) and take real parts. We obtain
\[
        \left|\operatorname{Tr}_{K/\Q}(S\bar r)\right|
         = 2|\operatorname{Re}(S\bar r)|
         \le 2/\sqrt\lambda <1 .
\]
The trace is integral, so \(S/r\) has zero real part.
It follows from \(1/r^2=\lambda+(S/r)^2\) that \(r^2\)
is real. Hence \(Z\in\Z\setminus\{0\}\). We do not need
to know its sign.

\paragraph{Descent of the fast point.}
For clarity we give the short argument for complex embeddings.
If \(T\in\mathcal O_K\), \(|T|\ge5\) and
\(J^2-(T^2-1)X^2=1\) over \(\mathcal O_K\), choose
\(w^2=T^2-1\) so that \(R_1=|T+w|\ge1\).
Then \(R_1+R_1^{-1}\ge2|T|\), giving \(R_1>9\).
Multiply \(J+wX\) by a power of \(T-w\) to put its modulus
between \(R_1^{-1/2}\) and \(R_1^{1/2}\). This multiplication
preserves the integrality of the coefficient pair \((J',X')\).
Subtracting the inverse gives
\[
           |X'|\le\frac{\sqrt{R_1}+1/\sqrt{R_1}}{R_1-1/R_1}
                    =\frac1{\sqrt{R_1}-1/\sqrt{R_1}}<1 .
\]
Thus \(X'=0\), so \(J'=\pm1\) and
\((J,X)=\eta(T_n(T),D_n(T))\) for some \(n\in\Z\),
\(\eta=\pm1\).

In our case \(D_*=|D|^2\), so
\[
 |Z|=100F^2|D|^{24}|U|^2|q|^k|N|^2|i+5y|
                   \ge D_*^{12}|qN|.
\] Since every nonzero
integer of \(K\) has modulus at least one, this gives
\[
 |1-T_0+U^2Z^2|\ge |Z|^2-1-D_*\ge |Z|^2/2,\qquad |T|\ge5 .
\]
As before, at every prime dividing \(L\) all terms of
\(\Psi\) other than the digit fraction are integral, since
\(L\) is coprime to \(F U N\). We obtain
\[
        h+LE+L^2v+L^3Y\equiv X\equiv\eta n\pmod{L^4}.
\]
Here \(|h|,|E|,|Y|\le D_*\) and
\(|v|\le (|q|+1)/2\le |Z|\). Thus each digit has modulus
less than \(|L|/4\). Subtract the conjugate congruence and
divide successively by the nonzero rational integer \(L\).
Each digit difference is a multiple of \(L\) of modulus less
than \(|L|\), hence vanishes. This proves \(h,E,v,Y\in\Z\).

Now \(M\in\Z\setminus\{0\}\) gives \(y\in\Z\) from \(Z\),
and \(T\in\Z\) gives \(J,X\in\Z\) from the fast pair.
Thus \(x\in\Z\) as well. Subtracting the digit fraction
from \(\Psi\), the valuation argument in
Section~\ref{sec:real102} proves the remaining divisibilities.
Since \(U\mid Z\) and \(N\equiv1\bmod U\), we again have
\(T\equiv T_0\bmod U\) and \(T\equiv1\bmod N\).
Transferring the same signed index to the original base
\(1+N(T_0-1)\) proves \(e\in\mathcal A\).
If \(t\) were real it would also be rational. Separation
over \(\Q\) would then force both \(S,r\) to be ordinary
integers, contradicting \(S^2+\lambda r^2=1\) and \(r\ne0\).

\paragraph{Lifting to an arbitrary order.}
Write \(K=\Q(\sqrt{-d})\) with \(d\ge1\) squarefree and
fix \(f>0\) with \(\Z+f\mathcal O_K\subseteq R\).
Choose one of \(9,18\) for which \(\lambda d\) is nonsquare.
This is possible since their ratio is two. Choose an ordinary
Pell unit \(A_1+b\sqrt{\lambda d}>1\) of norm one with
\(A_1,b>0\) and \(5\mid b\). Put \(d_1=\lambda db^2\)
and define \(S_j,Z_j\) by
\[
               S_j+\sqrt{d_1}Z_j=(A_1+\sqrt{d_1})^j .
\]
Take the affirmative slow data, \(P_0\), and \(q,N,M\) by
the lifting argument of Section~\ref{sec:real102}.
The same choice of \(j\) works. Indeed \(5\nmid\lambda\),
so \(c=\nu_5(M)\) and \(\nu_5(db^2)=\nu_5(d_1)\) have the
same parity. The order argument away from five and the
binomial expansion at five give
\[
 \nu_5(Z_j)=(c-\nu_5(db^2))/2,\qquad
 P_0\mid Z_j,\qquad 2f|U|N\mid Z_j,
\]
with \(M\mid Z_j\) locally away from five. Take
\[
            S=S_j,\qquad r=b\sqrt{-d}\,Z_j,\qquad Z=db^2 Z_j^2 .
\]
Then \(r\in R\), both root equations hold, and \(Z/M\)
is an integer prime to five. Its residue chooses \(i\) and
gives \(y\in\Z\). As \(L\) is coprime to \(P_0N\), choose
\(n\) by the same three congruences as in the real proof.
Here \(T\) is an ordinary integer, so the new pair
\(J=T_n(T),X=D_n(T)\) satisfies all tests over \(\Z\).
In particular \(x\in\Z\), and all fractions in \(\Psi\)
are integers. The expression defining the terminal \(t\)
belongs to \(R\) because every root belongs to \(R\).
\end{proof}

\begin{corollary}\label{cor:quadratic102}
Under the same hypotheses one integer polynomial
\(G\) represents \(\mathcal A\) over all quadratic orders. For each such order \(R\) and each \(e\in\mathbb N\)
one has
\[
 e\in\mathcal A
 \quad\Longleftrightarrow\quad
 \exists\,\mathbf u\in R^6\quad G(e,\mathbf u)=0
 \quad\Longleftrightarrow\quad
 \exists\,\mathbf u\in\Z^4\times R^2\quad G(e,\mathbf u)=0 .
\]
No such input gives a zero in \(\Z^6\).
\end{corollary}
\begin{proof}
Take the product of \(G_-\) with the polynomial of
Theorem~\ref{th:real102}, using the growth factors above.
In an imaginary quadratic field a zero of the real factor
would give integral \(S,r\) with \(S^2-r^2=1\) and
\(r^2=Z\ne0\). The unit \(S+r\) has modulus one, so
\(2r=(S+r)-(S+r)^{-1}\) gives \(|r|\le1\).
But \(Z\) is a nonzero multiple of \(100\) in the ring of
integers, a contradiction. The opposite exclusion was proved
in Theorem~\ref{th:imaginary102}. Thus precisely the factor
for the given signature can contribute solutions. The two
theorems give the equivalences and the exclusion of rational
integer zeros.
\end{proof}

\appendix
\section{A lower bound by truncated inclusion and exclusion}
\begin{lemma}\label{lem:rough}
Let \(z\) be large. For a subset of the primes \(y_0<p\le z\)
let forbidden events have model probabilities \(0\le g_p\le8/p\).
For sufficiently large absolute \(y_0\) the indicator of
avoiding all events has a pointwise lower bound by a signed
sum of intersections. Their squarefree indices satisfy
\(d\le z^{1030}\), each used at most twice. In the independent
model the expected lower bound is at least
\(\frac12\prod_p(1-g_p)\).
\end{lemma}
\begin{proof}
Put \(k=256\). In band \(z^{2^{-i-1}}<p\le z^{2^{-i}}\)
with \(i\ge0\), omit all unused primes. The sum of the
probabilities is at most \(16\) by Mertens' theorem, so
the avoidance probability \(V_i\) is at least \(e^{-32}\).
Write \(I_i\) for the actual indicator of avoidance and
let \(U_i,L_i'\) be the even and odd truncations through
\(2(k+i)\) and \(2(k+i)+1\) terms in the number of events
intersected. Bonferroni gives \(L_i'\le I_i\le U_i\).
Telescoping and nonnegativity give
\[
 \prod_i I_i\ge\prod_i U_i-
           \sum_i(U_i-L_i')\prod_{j\ne i}U_j .
\]
Only finitely many bands contribute. In the independent model
\(\mathbb E U_i\ge V_i\) and for \(a=2(k+i)+1\) one has
\(\mathbb E(U_i-L_i')\le16^a/a!\). Thus the sum of losses
relative to the upper product is bounded by
\(e^{32}\sum_{i\ge0}8^{-2(k+i)-1}<1/2\), using
\(a!\ge(a/e)^a\). The index bound follows from
\(\sum_{i\ge0}(2k+2i+1)2^{-i}=1030\). A selected subset
determines the band counts, so at most one correction can
contain it in addition to the upper product.
\end{proof}

\section[How small can the sign multiplier be?]{How small can the sign multiplier be?}
\label{sec:roughspin}

The sign test in \cite[Lemma 8.1 and Proposition 8.1]{SX}
gives an odd multiplier after the coefficients of the test and
the old period have been fixed. There is a uniform polynomial
bound for this choice. In fact, many choices give square-free
values with a bounded number of prime factors. The count below
is uniform even when the coefficient and the period grow together.

Write \(N(q)=1+Cq^2\) and put
\[
       \eta=1/100000,\qquad A_0=2000000 .
\]
In this section \(X\) denotes a height bound. Call a nonzero integer
\(z\)-rough if every prime dividing it exceeds \(z\), allowing
units. Implied constants in the next theorem are absolute.

\begin{theorem}\label{th:roughspin}
Let \(C,P,m\) be positive integers, \(192\mid C\).
Fix \(b\bmod m\) with \(\gcd(bN(b),m)=1\).
For an effective absolute constant \(K\), at every
\(X\ge K(CmP)^{A_0}\) there are
\[
                 \gg \frac{X}{(Cm)^4(\log X)^9}
\]
distinct odd integers \(q\equiv b\bmod m\), \(|q|\le X\),
such that
\begin{enumerate}
\item \(qN(q)\) is square-free, \(X^\eta\)-rough and coprime to \(P\),
\item \(N(q)=a^2+b_1^2\) with \(\gcd(a,b_1)=1\).
\end{enumerate}
Consequently all primes in \(N(q)\) are \(1\bmod4\) and the
total number of prime factors of \(|q|N(q)\) is at most \(5/\eta\).
For \(m=1\) one may require \(q>0\).
\end{theorem}

For the full range \(64\mid C\) of \cite[Lemma 8.1]{SX}, if
\(3\nmid C\), apply the theorem with \(9C,3P,1\) and use
\(q=3q'\). Then \(qN(q)\) is still square-free, and all its
prime factors except the single factor three exceed the indicated
cutoff for \(q'\). In particular \(\gcd(N(q),P)=1\).
When \(C\equiv2\bmod3\) and \(3\mid P\), a factor three in
\(q\) is unavoidable. The chart coefficient
\(C=4(4\alpha+2)U^2\), with \(\alpha\ge0\) and \(24\mid U\),
always satisfies \(192\mid C\).

\subsection{A uniform count on a quaternion order}

Put \(D=C/4\), where for now \(64\mid C\) suffices. In
the rational quaternion algebra \((-1,D)\) use the order
\[
 \mathcal O=\Z[i]+\Z[i]j,\qquad i^2=-1,\quad
 j^2=D,\quad ji=-ij .
\]
Write \(\Gamma=\mathcal O^1\) for its group of reduced norm one.
For \(g=z+w j\), \(z=r+si,\ w=t+ui\), the defining relation is
\(r^2+s^2-D(t^2+u^2)=1\). Direct multiplication gives
\begin{equation}\label{eq:spinorbit}
 \begin{aligned}
  q(g)&=ru-st,& a+b_1i&=z^2-Dw^2,\\
  gjg^{-1}&=(a+b_1i)j+2Dq(g)i,&
  a^2+b_1^2&=1+Cq(g)^2 .
 \end{aligned}
\end{equation}
Indeed the pure \(i\)-term is \(D(w\bar z-z\bar w)\).
Use the real matrices
\[
 i\longmapsto\begin{pmatrix}0&-1\\1&0\end{pmatrix},
 \qquad j\longmapsto\begin{pmatrix}\sqrt D&0\\0&-\sqrt D\end{pmatrix}.
\]
With \(o=\sqrt{-1}\) in the hyperbolic upper half-plane,
\[
  H(g):=\cosh d(o,go)=r^2+s^2+D(t^2+u^2),\qquad
  2\sqrt D\,|q(g)|\le H(g).
\]
The identity for distance is half the sum of the four squared
matrix entries. The inequality follows by Cauchy--Schwarz.

For \(4\mid L\), let \(\Gamma(L)\) be the kernel of reduction
modulo \(L\mathcal O\), and let \(V_L\) be the hyperbolic area of
its quotient. Since \(-1\notin\Gamma(L)\), a coset counts each
projective matrix only once.

\begin{lemma}\label{lem:spinball}
We have \(1\ll V_L\ll D^4L^4\). Uniformly for \(g_0\in\Gamma\)
and \(X\ge2\),
\[
 \#\{g\in\Gamma(L)g_0:H(g)\le X\}
      =\frac{2\pi(X-1)}{V_L}+O(X^{15/16}).
\]
\end{lemma}
\begin{proof}
Take a maximal order \(\mathcal O'\) containing \(\mathcal O\)
and let \(d_B\) be the reduced discriminant of the algebra.
The trace pairing of the given basis has absolute determinant
\((4D)^2\). Thus \([\mathcal O':\mathcal O]=l=4D/d_B\).
Since \(l\mathcal O'\subseteq\mathcal O\), the principal subgroup
of level \(lL\) in \((\mathcal O')^1\) lies in \(\Gamma(L)\).
In particular the projective group is congruence.
The index of that principal subgroup in the maximal order group is at most \((lL)^4\) by counting residues.
The projective norm-one group of \(\mathcal O'\) has coarea
\((\pi/3)\prod_{p\mid d_B}(p-1)\), including the split case
\cite[Chapters 15 and 39]{Voight}. These facts give both bounds.

Here is the uniformity argument for the error term. On the
congruence quotient the nonconstant spectrum of the nonnegative
Laplacian lies in \([3/16,\infty)\) by the congruence spectral gap
\cite[\S4.7]{BD}. This applies to division algebras as well as
the split algebra. For a ball of radius \(R\), write \(B_R\)
for integration over that ball on the universal cover, acting on
lifted functions. On constants its multiplier is
\(2\pi(\cosh R-1)\). On the orthogonal complement its norm is
\[
             \ll (1+R)e^{3R/4}.
\]
For detail, the circular mean at distance \(v\) has multiplier
\[
 \phi_\sigma(v)=\frac1{2\pi}\int_{-\pi}^{\pi}
       (\cosh v-\sinh v\cos\theta)^{-\sigma}\,d\theta
\]
at the spectral value \(\sigma(1-\sigma)\), with
\(1/2\le\Re\sigma\le3/4\). This formula follows by averaging
the hyperbolic Laplace equation in polar coordinates. Both
the integral and the mean solve the radial equation
\(f''+\coth(v)f'+\sigma(1-\sigma)f=0\) with data \(1,0\)
for the multiplier at zero. Equivalently one first applies
the spectral theorem on bounded spectral intervals to the
mean equation, then passes to the limit by the \(L^2\)
contraction of circular averages. This includes continuous spectrum.
For \(v\ge1\) the denominator is comparable to
\(e^{-v}(1+e^{2v}\theta^2)\). Integration gives
\(|\phi_\sigma(v)|\ll(1+v)e^{-v/4}\). Integrate against
\(2\pi\sinh v\,dv\) to obtain the norm bound.

Use probability densities constant on balls of radius
\(\epsilon=cX^{-1/16}\) about \(o\) and \(g_0o\), for an absolute
small \(c>0\). Both balls project injectively. Indeed \(H\) is
integral, and the only elements of \(\Gamma\) fixing \(o\)
are \(\pm1,\pm i\), of which only \(1\) lies in \(\Gamma(L)\).
Normality gives the same displacement bound at \(g_0o\).
The two densities have \(L^2\) norms \(O(\epsilon^{-1})\).
Put \(R=\operatorname{arcosh}X\). Unfolding the pairing of the
densities with \(B_{R-2\epsilon}\) and \(B_{R+2\epsilon}\)
bounds the desired count below and above by the triangle
inequality. The error is
\[
 O\left(\frac{X\epsilon}{V_L}
        +\epsilon^{-2}X^{3/4}\log(2X)\right)
      =O(X^{15/16}),
\]
as asserted.
\end{proof}

\subsection{Prescribing a residue and sifting the orbit}

The following description also permits local factors forced by
a progression. For a finite set of primes \(\mathcal T\) write
\([u]_{\mathcal T}=\prod_{p\in\mathcal T}p^{\nu_p(u)}\) for \(u\ne0\).

\begin{lemma}\label{lem:spinlocal}
Let \(p\) be any prime and \(q_0\in\Z_p\). Suppose
\(p\nmid N(q_0)\) when \(p\equiv3\bmod4\).
There is \(g\in(\mathcal O\otimes\Z_p)^1\) with
\(q(g)=q_0\) and at least one of \(a,b_1\) a unit.
At an odd prime \(p\ge5\), the proportion \(\rho_p\)
of norm-one residues modulo \(p\) with \(p\mid q(g)N(q(g))\)
satisfies
\[
                      \rho_p<1,\qquad \rho_p\le 8/p .
\]
For any finite set of primes and prescribed prime powers,
the reductions of actual elements of
\((\mathcal O\otimes\Z_p)^1\) at those powers lift
simultaneously to \(\Gamma\).
\end{lemma}
\begin{proof}
For \(p\mid D\) take the simple root \(R\equiv1\bmod p\)
of \(R^2-R-Dq_0^2=0\). At two it is \(1\bmod8\) because
\(16\mid D\). Thus \(r^2=R\) has a unit solution.
Set \(s=t=0,\ u=q_0/r\). The norm equals one and \(N(q_0)\)
is a unit. For odd \(p\mid D\) the reduction has
\(r^2+s^2=1\) and \(t,u\) free, so \(ru-st\) is uniform
and \(\rho_p=1/p\).

For \(p\nmid 2D\) we may identify the local order with
\(M_2(\Z_p)\). Indeed it is maximal with unit reduced
discriminant, and the algebra is split. Take \(a^2+b_1^2=N(q_0)\)
with a unit coordinate. For a unit on the right use the
surjectivity of the norm modulo \(p\) and simple lifting.
For a nonunit, \(-1\) is a square in \(\Z_p\), so take the two
linear factors of the sum of squares to be \(1,N(q_0)\).
The trace-zero matrix
\[
                  W=(a+b_1i)j+2Dq_0i
\]
satisfies \(W^2=D\). Both \(W\) and \(j\) have separable
characteristic polynomial modulo \(p\), so each has a cyclic
basis over \(\Z_p\) by lifting a cyclic vector. They are
conjugate. The centraliser of \(j\) in the invertible matrices
has determinant map onto \(\Z_p^\times\). It is the norm of
the split or unramified quadratic algebra \(\Z_p[j]\), again
surjective on units by lifting. Adjust the conjugator to have
determinant one. Uniqueness of the coefficients in
\eqref{eq:spinorbit} gives the required \(q_0\).

Over \(\F_p\) the same argument gives one orbit for all such
matrices, including those with \(a=b_1=0\) when they occur.
Each has \(p-1\) or \(p+1\) preimages according to the type of
the torus. For each of at most three forbidden values of \(q\)
there are at most \(2p\) pairs \((a,b_1)\). The group has
\(p^3-p\) elements, giving \(\rho_p\le6/(p-1)\le8/p\).
Some \(q\) is allowed, and the first part lifts it.
Every norm-one residue at an odd prime lifts locally since
the norm equation has a nonzero partial derivative there.
Finally the norm-one group over \(\Q\) is simply connected,
absolutely almost simple and split at infinity. Strong
approximation away from infinity \cite[Chapter 28]{Voight},
using the local order groups at all omitted finite places,
gives simultaneous lifting. This uses ordinary strong
approximation on the group.
\end{proof}

At two, a formal norm-one residue need not come from a local
group element. For example \((1,2,0,0)\bmod4\) has norm one
modulo four, but every lift has norm five modulo eight.
The calculation with \(R\) provides actual local elements.

Take an absolute, sufficiently large \(y_0\ge 5\), as in the
band estimate in Lemma~\ref{lem:rough} with sieve bound eight.
Fix a coset of \(\Gamma(L)\), with \(4\mid L\) and all primes
up to \(y_0\) dividing \(L\). Let \(\mathcal T\) be the primes
dividing \(L\). We require on the coset that \(q\) be odd,
that \(a,b_1\) be primitive at each prime in \(\mathcal T\),
and that
\[
                [qN(q)]_{\mathcal T}=F
\]
be constant. Suppose \(F\le L\).

\begin{lemma}\label{lem:spinrough}
For \(X\ge K_1(CL)^{750000}\), with \(K_1\) effective and
absolute, at least
\[
                \gg \frac{X}{(CL)^4 F(\log X)^9}
\]
different values \(q=q(g)\) occur in the coset with \(H(g)\le X\)
and \(qN(q)/F\) square-free and \(X^\eta\)-rough.
Their representations in \eqref{eq:spinorbit} are primitive.
\end{lemma}
\begin{proof}
Put \(z=X^\eta\), \(M_X=2\pi(X-1)/V_L\).
For square-free \(d\) composed of primes \(p\le z\) outside
\(\mathcal T\), the number of elements with \(d\mid qN(q)\)
is
\[
 M_X\prod_{p\mid d}\rho_p+O(d^4X^{15/16}).
\]
Indeed the coset splits into all residue classes at those
primes by Lemma~\ref{lem:spinlocal}. The index
\(V_{Ld}/V_L\) is their number, at most \(d^4\).
Use Lemma~\ref{lem:spinball} on each class.

Apply the inclusion and exclusion argument of
Lemma~\ref{lem:rough} with \(k=256\), omitting primes in
\(\mathcal T\). The only inputs to its band truncations are
multiplicativity of the main proportions and the bound
\(\rho_p\le8/p\). Each band has sum of proportions at most
\(16\). The relative loss from the lower truncations is less
than \(1/2\). The square-free products used satisfy
\[
    d\le z^{4k+6}=X^{1030/100000}.
\]
Each product occurs at most twice. The sum of all errors is
\(O(X^{15/16+5150/100000})=O(X^{0.989})\).
The product of the surviving proportions is
\(\gg(\log X)^{-8}\) by Mertens' estimate. Hence the number of
surviving group elements is
\begin{equation}\label{eq:groupcount}
               \gg\frac{X}{(CL)^4(\log X)^8}.
\end{equation}

We next pass to distinct integers before removing large
square factors. For fixed \(q\), there are at most
\(4\tau(N(q))\) ordered signed representations by two squares,
where \(\tau\) counts positive divisors. This follows by
factorisation in the Gaussian integers. On the sifted set the
part of \(N(q)\) outside \(\mathcal T\) has at most \(5/\eta\)
prime factors with multiplicity, since \(C\le X\) and
\(|q|N(q)\le 2X^4\). The remaining part divides \(F\).
Thus there are \(O(F)\) pairs, with an absolute constant.
For a fixed pair and \(q\) all preimages lie in a translate
of the centraliser
\[
      \{r+tj:r,t\in\Z,\ r^2-Dt^2=1\}.
\]
For two preimages in the ball their quotient has displacement
at most \(2\operatorname{arcosh}X\). In the displayed diagonal
representation its expanding factor is therefore \(O(X)\).
For square \(D\) the centraliser has just two elements. Otherwise
the absolute values of its distinct units modulo sign have
logarithms separated by an absolute positive constant, since
a norm-one unit of absolute value above one has absolute trace
at least three. Hence there are \(O(\log(2X))\) preimages per
pair. Dividing \eqref{eq:groupcount} gives the stated order of
magnitude before the square exclusions.

For nonzero \(|q|\le X\), squares \(p^2\mid q\) with \(p>z\)
remove \(O(X/z)\) possibilities. Since \(\gcd(q,N(q))=1\),
it remains to count \(p^2\mid N(q)\). For \(z<p\le X^{2/3}\)
there are at most two roots modulo \(p^2\), giving a total of
\(O(X/z+X^{2/3})\). For larger \(p\), put \(k=N(q)/p^2\).
Then
\[
          k\le 2CX^{2/3},\qquad (kp)^2-Ckq^2=k .
\]
If \(Ck\) is a square, factor the left side over \(\Z\) to
get at most \(2\tau(k)\) choices. Otherwise
\(kp+q\sqrt{Ck}\) generates an integral ideal of norm \(k\)
in the real quadratic field \(\Q(\sqrt{Ck})\).
There are at most \(\tau(k)\) such ideals, by the split, inert
and ramified alternatives at each prime. Both embeddings of the
generator have size bounded by an absolute power of \(CX\),
and their product is \(k\ge1\). Ratios of generators of the
same ideal are norm-one units, so the same trace bound gives
\(O(\log(2CX))\) possibilities per ideal. Summation using
\(\sum_{k\le W}\tau(k)\le W(1+\log W)\) gives the total loss
\[
                O(X^{1-\eta}+CX^{2/3}\log^2(2CX)).
\]
It is smaller than half the distinct-value lower bound once
\(K_1\) is large. For the first term use
\((CL)^4 F\le (CL)^5\) and \(5/750000<\eta\).
Outside \(\mathcal T\), a common divisor of \(a,b_1\) would
supply an excluded square. Primitivity at the remaining
primes was imposed on the coset.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:roughspin}]
Take \(L=4m\prod_{p\le y_0}p\).
At primes dividing \(m\) prescribe \(q=b\) locally. At
other primes dividing \(L\) prescribe a class avoiding
\(qN(q)=0\bmod p\). At two and three use one, possible
because \(192\mid C\). At larger primes at most three
residues are forbidden. By Lemma~\ref{lem:spinlocal} take a
group coset modulo \(L\) realising these choices. Here \(F=1\).
Lemma~\ref{lem:spinrough} gives the count, since \(L\ll m\)
and \(X^\eta>P\) after increasing \(K\). A prime \(3\bmod4\)
dividing the represented number would divide both coordinates,
which proves the splitting assertion. For \(m=1\) taking
absolute values loses at most a factor two.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}